\documentclass[11pt]{article}
\pdftrailerid{}
\newcommand{\mapdelim}[2]{%
  \pdfglyphtounicode{#1big}{#2}\pdfglyphtounicode{#1Big}{#2}%
  \pdfglyphtounicode{#1bigg}{#2}\pdfglyphtounicode{#1Bigg}{#2}}
\mapdelim{parenleft}{0028}\mapdelim{parenright}{0029}
\mapdelim{bracketleft}{005B}\mapdelim{bracketright}{005D}
\mapdelim{braceleft}{007B}\mapdelim{braceright}{007D}
\mapdelim{floorleft}{230A}\mapdelim{floorright}{230B}
\mapdelim{ceilingleft}{2308}\mapdelim{ceilingright}{2309}
\mapdelim{slash}{002F}\mapdelim{radical}{221A}
\pdfglyphtounicode{summationtext}{2211}\pdfglyphtounicode{summationdisplay}{2211}
\pdfglyphtounicode{producttext}{220F}\pdfglyphtounicode{productdisplay}{220F}
\pdfglyphtounicode{integraltext}{222B}\pdfglyphtounicode{integraldisplay}{222B}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Fully dynamic longest increasing subsequences with near-square-root update time},pdfauthor={},pdfcreator={},pdfproducer={}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\allowdisplaybreaks[1]
\newcommand{\file}[1]{{\small\texttt{\detokenize{#1}}}}
\newcommand{\head}[1]{\par\smallskip\noindent\textit{#1}\enspace}
\newcommand{\lgx}{\log_2}

\newcommand{\arx}[1]{\mbox{\href{https://arxiv.org/abs/#1}{arXiv:#1}}}
\title{Fully dynamic longest increasing subsequences\\with near-square-root update time}
\author{}
\date{\vspace{-1.5em}December 2026}

\begin{document}
\maketitle

\begin{abstract}
For a sequence of capacity $n$, each insertion, deletion or substitution
at an arbitrary rank returns the exact length of a longest strictly
increasing subsequence in deterministic worst-case time
$O(\sqrt n\log^2 n)$ for $n\ge 2$. Preprocessing and peak
storage take $O((n+1)\log^2(n+2))$ steps and words, respectively.
Adding one incoming pile top to a block produces at most one extra
outgoing top. We find that key by searching for a rank disagreement.
Normalizing groups of interval scores lets us repair the search
structure along a single path. A proof in Lean covers a fixed comparison
RAM program, including the construction and replacement of the blocks.
\end{abstract}

\section{Introduction}
A single insertion can change the best increasing subsequence ending
at each of many later positions. Inserting a new minimum before an increasing word shifts the top at every old pile index
yet adds just one key to the set of tops. We ask how much information must
actually pass through each intervening block to maintain the length
of the best subsequence in the entire sequence.

Let $n\ge 0$ be a supplied capacity. Initially we are given any word
of length at most $n$ over a linearly ordered set. At length $s$, an
insertion at rank $i$ places a key after exactly $i$ keys, where
$0\le i\le s<n$. A deletion or substitution removes or replaces the
key at rank $0\le i<s$. A subsequence uses positions in increasing
order. Its keys must increase strictly. In particular, two copies of a
key cannot both contribute. The empty word has answer zero.

\begin{theorem}\label{thm:main}
One deterministic comparison RAM program maintains the exact length
with the following worst-case bounds. Put $N=n+1$, $L=1+\lfloor\lgx N\rfloor$
and $b=\max(1,\lceil\sqrt n\rceil)$.
\[
\begin{array}{ll}
 \text{Initialize and report} & O(NL^2)\ \text{steps}\\
 \text{Insert, delete or substitute and report} & O(bL^2)\ \text{steps}\\
 \text{Read the current length} & O(1)\ \text{steps}\\
 \text{Peak storage} & O(NL^2)\ \text{words}
\end{array}
\]
The bounds hold for arbitrary legal histories, even when subsequent
requests depend on the returned states and elapsed times.
\end{theorem}

Each key occupies one atomic field and supports copying and comparison
in constant time. Numerical words have $O(\log(n+2))$ bits. We use
random access, integer addition, subtraction, multiplication, halving,
comparisons and branches. The reported object is a length. The machine
does not output a witnessing subsequence.

\subsection{Earlier bounds}
Table~\ref{tab:history} compares update guarantees for the global
problem. For this comparison, use the maximum sequence length allowed
over a history. Our bounds continue to use that supplied capacity
after deletions, even if the current length becomes much smaller.

\begin{table}[ht]
\centering\small
\caption{Worst-case updates for exact length. Here $r$ is the LIS length.
The first row uses a logarithm bounded below by a constant.}\label{tab:history}
\begin{tabular}{@{}lll@{}}
\toprule
Work & Time & Guarantee\\
\midrule
Chen, Chu and Pinsker (2013)~\cite{CCP} &
 $O(r\log(2+n/r))$ & Output-sensitive, $r>0$\\
Kociumaka and Seddighin (2021)~\cite{KS} &
 $O(n^{2/3}\log^4 n)$ & Randomized\\
Theorem~\ref{thm:main} & $O(bL^2)$ & Deterministic\\
\bottomrule
\end{tabular}
\end{table}

Chen, Chu and Pinsker give an insertion bound in terms of $r$ and
describe the extension to deletions. Their separate subsequence query
takes $O(r+\log n)$ time. Their update estimate can be linear when
$r$ is a constant fraction of $n$. Kociumaka and Seddighin obtain a
sublinear bound independent of $r$. Theorem~7 of the March 2021
version of~\cite{KS} gives correctness probability at least $1-n^{-10}$
at each step in their setting. Their block conversion gives a worst-case
bound. With direct sequence access their analysis gives
$O(n^{2/3}\log^3 n)$, with another logarithm for maintaining access
under rank edits. Our bound improves the exponent in both comparisons.
We use no independence assumption on the updates.

Gawrychowski and Janczewski~\cite{GJ} obtain polylogarithmic update
time for fixed relative approximation error. Their conditional lower
bounds~\cite{GJlower} address weighted LIS under APSP and arbitrary
subarray queries under OMv. Here every selected item contributes one,
and we ask only about the whole word. The order on the keys is total.
The theorem makes no assertion about chains in higher-dimensional
partial orders.

\head{Static ranges.}
Monge matrices provide efficient representations of many interval
scores~\cite{GGK}. In October 2026 Korogi~\cite{Korogi} gave a
static positive-weight range index with $O(n\log^2 n)$ preprocessing
and $O(\log n)$ value queries. Its method of merging ordered groups
of endpoints motivates the construction in Section~\ref{sec:static}.
In November 2026 di Gravina and Di Gregorio~\cite{DD} gave deterministic
algorithms for batches of range queries. Their composition of frontiers
is closely related to the maximization below. Their independent edit
queries start from a fixed sequence. In the online problem every edit
changes the input to the next one. We build our local index from the
raw word and account for each subsequent repair.

\subsection{Proof idea}
Cut the sequence into about $\sqrt n$ consecutive blocks. At a cut
store the tops of the piles in patience sorting~\cite{AD}. A block
acts as a function on incoming sets of tops. We will apply this function
to two nearby arguments, with the old result already stored.

A useful distinction is between inserting a letter \emph{in} a block
and adding one top to its \emph{input}. In the latter case the output
can only gain one top, though it may gain a different key. For example,
take the word $(4,2,5)$ and the two inputs in Table~\ref{tab:example}.
The extra $3$ becomes a $4$. Searching ranks at the old input keys
alone could miss the first disagreement.

\begin{table}[ht]
\centering\small
\caption{An extra top through three steps. Each step replaces the least
top at least the new letter, appending if there is none.}\label{tab:example}
\begin{tabular}{@{}llll@{}}
\toprule
Input & After $4$ & After $2$ & After $5$\\
\midrule
$\{1,6\}$ & $\{1,4\}$ & $\{1,2\}$ & $\{1,2,5\}$\\
$\{1,3,6\}$ & $\{1,3,4\}$ & $\{1,2,4\}$ & $\{1,2,4,5\}$\\
\bottomrule
\end{tabular}
\end{table}

Section~\ref{sec:rank} gives the rank formula. Sections~\ref{sec:jump}--\ref{sec:repair}
give an $O(L^2)$ repair for unchanged blocks. Section~\ref{sec:edit}
reduces an edit to local rebuilding and such repairs.
Sections~\ref{sec:schedule}--\ref{sec:check} cover scheduling, costs
and verification.

\section{The frontier at a cut}\label{sec:rank}
For a finite set $T$ define $R_T(y)=|\{z\in T:z\le y\}|$ and
$A_T(y)=|\{z\in T:z<y\}|$. A step on $x$ removes the least element
at least $x$ if one exists, then inserts $x$. In particular a repeated
top leaves the set unchanged. Write $P(T,W)$ for the set after scanning
$W$ from left to right starting at $T$, and $P(W)=P(\varnothing,W)$.
We call the set at a cut the \emph{frontier}.

\begin{lemma}\label{lem:cap}
For any downward closed set $I$, the number of tops of $P(T,W)$ in $I$
is the optimum length restricted to $I$ in the increasing listing of
$T$ followed by $W$.
\end{lemma}
\begin{proof}
The assertion holds initially. A letter outside $I$ leaves both
quantities unchanged. For a letter $x\in I$ and current tops $S$, the
new count is
\[
 \max\{|S\cap I|, A_S(x)+1\}.
\]
Indeed a top in $I$ is erased exactly when the old count exceeds
$A_S(x)$. The same recurrence holds for the optimum, by skipping $x$
or appending it to a best chain strictly below $x$. Induction for all
downward closed sets at once proves the claim.
\end{proof}

\begin{lemma}\label{lem:extra}
For $S\subseteq T$ we have $P(S,W)\subseteq P(T,W)$, and
$|P(T,W)|-|P(S,W)|\le |T|-|S|$.
\end{lemma}
\begin{proof}
Any old element of the smaller set removed by a step in the larger
set is also the successor removed in the smaller set. Both insert the
same element. Growth of the larger set requires absence of a successor,
so the smaller then grows as well. Iterate the two conclusions.
\end{proof}

\begin{lemma}\label{lem:filter}
For an upper segment $H$ write $W|H$ for the filtered word.
Then $P(W)\cap H\subseteq P(W|H)$. The inclusion persists if we
prefix the filtered word by an arbitrary word.
\end{lemma}
\begin{proof}
A step outside $H$ can only remove high tops. A step inside $H$ acts
on the high tops independently of the others, so Lemma~\ref{lem:extra}
preserves the inclusion. The prefix gives a starting set containing
the empty set, and the same lemma applies again.
\end{proof}

Let $k_0<\cdots<k_{m-1}$ be the distinct keys of a block $W$.
Write
\[
 L_i(y)=R_{P(W|[k_i,\infty))}(y),\qquad a_i=A_T(k_i).
\]
We use intervals as notation for cuts in the key order. The row
indexed by $i$ is eligible at caps $y\ge k_i$.

\begin{proposition}\label{prop:transfer}
For every incoming frontier $T$,
\begin{equation}\label{eq:rank}
 R_{P(T,W)}(y)=\max\bigl(\{R_T(y)\}\cup
                 \{a_i+L_i(y): k_i\le y\}\bigr).
\end{equation}
Moreover, for $i<j$ and $k_j\le y\le z$,
\begin{equation}\label{eq:cross}
 L_i(z)-L_i(y)\le L_j(z)-L_j(y).
\end{equation}
\end{proposition}
\begin{proof}
Use Lemma~\ref{lem:cap} with cap $y$. A chain that skips $W$ gives
the first term. Otherwise let its first block key be $k_i$. At most
$a_i$ earlier elements can precede it, and the block part has length
at most $L_i(y)$. Conversely, the $a_i$ initial elements below $k_i$
can precede any optimal chain in $W$ restricted to $[k_i,y]$, even if
that chain begins above $k_i$. For~\eqref{eq:cross} filter row $i$
further to obtain row $j$. Every top of row $i$ in $(y,z]$ survives
by Lemma~\ref{lem:filter}.
\end{proof}

For two groups of rows with all left indices below all right indices,
compare their maximum eligible scores, giving an empty maximum value
zero. The right group wins strictly on a suffix of caps, possibly empty.
Indeed a winning right row continues to beat every left row
by~\eqref{eq:cross}, since every left row was already eligible.
The offsets $a_i$ cancel from the differences between caps.
The separate term $R_T(y)$ in~\eqref{eq:rank} can change between
successive block keys and will be evaluated directly.

\section{Merging profiles in one descent}\label{sec:jump}
A profile on the alphabet is a nonnegative nondecreasing integer
function, zero below the first key and constant between consecutive
keys, taking its new value at the key itself. It is constant above
the last key. With no keys we have just the zero profile.
Store its successive increments, or \emph{jumps}, at the leaves of a
binary tree on the keys. Bisect each list of at least two keys after
$\lfloor m'/2\rfloor$ of its $m'$ elements. Each internal node records
the sum of its descendants' jumps, called its mass. All profiles of a
block use the same subdivisions. We can read a prefix sum or add a
jump by visiting a single path, copying the path in the latter case.
Unchanged subtrees are shared.

\begin{lemma}\label{lem:merge}
Suppose $B>A$ on a suffix of columns and nowhere else. Given aligned
jump trees for $A,B$, the tree for $\max(A,B)$ takes $O(1+\log(m+1))$
steps and fresh nodes to construct.
\end{lemma}
\begin{proof}
At the beginning of a visited interval, $A$ still leads or ties
immediately before the interval. Let $g$ be its lead, initially zero.
Let $u,v$ be the two masses in the interval. We want jumps whose
prefix sums, when added to $g$, give the maximum of $g$ plus the first
local prefix sum and the second local prefix sum.

If $v\le g+u$, then $B$ fails to win at the last column of this
interval. Hence it fails throughout and we return the first subtree.
At a winning leaf the required jump is $v-g$. Otherwise let $u_0,v_0$
be the masses in the left children.
\begin{itemize}
\item If $v_0>g+u_0$, recurse in the left children with lead $g$
and take the right child of $B$. The lead has changed hands by the
midpoint, so all subsequent jumps are those of $B$.
\item If $v_0\le g+u_0$, use the left child of $A$ and recurse in the
right children with lead $g+u_0-v_0$. This is precisely the lead
before that child.
\end{itemize}
In either case link the two returned parts, adding their masses.
Induction proves the prefix identity. Only one child needs a recursive
call, and only constant work is done at each level.
\end{proof}

The adjustment at the winning leaf matters for scores with arbitrary
offsets. For instance, if the two profiles have values $(2,3,4)$
and $(0,2,7)$, the last jump of their maximum is $4$, whereas the
last jump of the second profile is $5$. The lead of one immediately
before the switch accounts for the difference.

\section{Compiling a block}\label{sec:static}
We first compute the static profiles $L_i$ from $W$. Storing all their
values separately could require a quadratic table. Instead we construct
jump trees for possible starting positions and recover the rows by
queries on those trees.

For a prescribed first position of value $x$ followed by a suffix $V$,
allow the empty choice as well as chains beginning at that position.
The resulting capped score is the rank function of
\begin{equation}\label{eq:start}
                \{x\}\cup P(V|(x,\infty)).
\end{equation}
For $y<x$ the value is zero. For $y\ge x$ the start contributes one
and its best continuation is given by Lemma~\ref{lem:cap}.
An earlier occurrence of the same value can use every continuation
available to a later occurrence.

\begin{lemma}\label{lem:starts}
For starts of values $x<z$, the score of the latter strictly exceeds
the former on a suffix of caps, possibly empty.
\end{lemma}
\begin{proof}
Below $z$ the latter cannot win. If $x$ occurs first, prepend that
position to any chain from the designated $z$ position. Otherwise
the relevant suffix is $z\,D\,x\,V$. From cap $z$ onwards the two
starts both contribute one. For the continuations, filter
$V|(x,\infty)$ further to values above $z$, then prefix the part of
$D\,x$ above $z$. By Lemma~\ref{lem:filter} every old top above $z$
survives. Thus the continuation from $z$ gains at least as much as
that from $x$ between any two caps in the common domain.
\end{proof}

\begin{proposition}\label{prop:static}
All $L_i$ of a length-$d$ block can be obtained in $O((d+1)L^2)$
steps and fresh words, given the comparison dictionaries of
Section~\ref{sec:dict}.
\end{proposition}
\begin{proof}
Form the distinct alphabet by ordered insertion. Create the bisected
tree on that alphabet and a zero jump tree. There are $O(d+1)$ nodes
in either. In a second tree on the same keys, a leaf holds the
profile~\eqref{eq:start} for the leftmost start with that key in the
processed suffix, or zero if absent. Each internal node stores the
maximum of its children's profiles.

For ordered groups of starts, strict victory of the higher group is
a suffix by Lemma~\ref{lem:starts}. Pick a winning high start and
compare it to each low start. Absent starts have score zero and
cannot spoil the property. Thus Lemma~\ref{lem:merge} applies. To
gather a suffix of leaves, descend towards its first leaf and combine
with whole right siblings where needed. The pieces remain in key
order, so the same lemma applies to every merge.

Initially all starts are absent. Scan the word from right to left.
For a new position $x$, gather the starts strictly above $x$.
Their maximum is the best continuation in~\eqref{eq:start}, since
every chain with first value above $x$ remains above $x$. Add a unit
jump at $x$, replace that leaf and rebuild its ancestors. Earlier
occurrences dominate later ones as observed above. This proves the
invariant after every step. Finally, gather the starts at least $k_i$
for each $i$. Their maximum gives exactly $L_i$.

Each gather or replacement uses $O(L)$ merges, each taking $O(L)$
steps. The initial bisections use $O(L^2)$ steps per node by rank
selection and splitting. There are $d$ scan steps and $m\le d$ final
queries. All new nodes, including temporary versions, fit the same
bound in words.
\end{proof}

\section{Repair after an input change}\label{sec:repair}
The quantities $a_i$ in~\eqref{eq:rank} now come from a particular
incoming frontier. They may all change at once. To avoid a scan, use
a tree on the row indices and store the following profile for every
nonempty node interval $[l,r)$:
\begin{equation}\label{eq:normal}
 E_{l,r}(y)=
 \max\bigl(\{0\}\cup\{a_j-a_l+L_j(y):l\le j<r,\ k_j\le y\}\bigr).
\end{equation}
The subtraction uses the first row of the group, even when that row
is not the maximizer. Each profile is nondecreasing, with jumps only
at keys of the block alphabet.

\begin{lemma}\label{lem:assemble}
After the static construction, the normalized tree can be built in
$O((m+1)L)$ additional steps given the rows. It supports an output
rank query at any key in $O(L)$ steps.
\end{lemma}
\begin{proof}
At leaf $l$ store $L_l$. At a split $p$ increase the right profile's
jump at $k_p$ by $a_p-a_l\ge 0$, using two strict rank queries on the
input. This adds the required offset exactly where the right group
has an eligible row. Below $k_p$ the right group cannot win. Above
or at $k_p$ the comparison is that of the two groups of original
scores with a common baseline removed. Proposition~\ref{prop:transfer}
and Lemma~\ref{lem:merge} give~\eqref{eq:normal} in one further path.
There are at most $m-1$ internal nodes for $m>0$.

If the minimum key is eligible, add $a_0$ to the root prefix sum
at $y$ and take the maximum with $R_T(y)$. Otherwise use $R_T(y)$
alone. This is~\eqref{eq:rank}, including for the empty alphabet.
The two rank queries and one prefix sum each take $O(L)$ steps.
\end{proof}

\begin{lemma}\label{lem:repair}
If the incoming set gains or loses a single key $x$, the normalized
tree can be repaired in $O(L^2)$ steps and fresh words.
\end{lemma}
\begin{proof}
Exactly the $a_j$ for which $x<k_j$ change, by the same signed unit.
All differences in~\eqref{eq:normal} are unchanged on any group wholly
on one side of that cut. At a split $p$ recurse left if $x<k_p$ and
right otherwise. The unvisited child has a uniform shift, so its
normalized tree stays valid. Recompute each visited ancestor from
its two children and the new frontier by Lemma~\ref{lem:assemble}.
The leaf needs no change. There is at most one recomputation of cost
$O(L)$ per level, including when the cut lies outside the alphabet.
\end{proof}

\begin{proposition}\label{prop:pass}
Given a block with its old input and output, and a new input equal
to the old input up to adding or removing one top, we can update both
the normalized tree and the stored output in $O(L^2)$ worst-case
steps and fresh words.
\end{proposition}
\begin{proof}
For the inputs, disagreement of closed ranks is either absent or
exactly the upper segment starting at their one extra key. Search
the two sets for the least key at which their ranks differ, taking
the smaller of the two successful answers if both searches succeed.
If neither succeeds the inputs coincide. Otherwise apply
Lemma~\ref{lem:repair} with the recovered key.

Write $O$ for the old output and $T'$ for the new input. Test
\[
                     R_O(y)\ne R_{P(T',W)}(y)
\]
using Lemma~\ref{lem:assemble}. By Lemma~\ref{lem:extra} the outputs
are comparable with excess at most one. The predicate is therefore
again an upper segment or empty. Search $O$, $T'$ and the block
alphabet, ignoring unsuccessful searches. The extra top must be in
their union, since any new output top is either an input top or a
block key. The first true key in the union is thus the extra itself.
Toggle its membership in $O$. If there is no such key, keep $O$.

Each search uses $O(L)$ probes of cost $O(L)$ and a final selection
of cost $O(L^2)$. There are only constantly many searches and one
dictionary change, giving the bound.
\end{proof}

In Table~\ref{tab:example} the offsets for the alphabet $2,4,5$
change from $(1,1,1)$ to $(1,2,2)$. The group on $4,5$ keeps its
normalized profile. The old and new output ranks agree below $4$ and
differ from $4$ onwards. The alphabet search finds $4$ although
neither incoming set contains it.

\section{Editing a chain of blocks}\label{sec:edit}
\subsection{The ordered dictionaries}\label{sec:dict}
We give the details of the tree operations to make the cost of a
probe explicit. A dictionary is an immutable binary tree with one
key per leaf, read in increasing order. A node records its weight
(number of leaves), length and last key. The two nonempty children
of each fork have weights within a factor of three. An empty tree
is represented separately.

\begin{lemma}\label{lem:dict}
For dictionaries of polynomial size in $N$, joining two ordered
pieces takes $O(L)$ steps. Splitting by rank, selecting by rank and
changing one key each take $O(L^2)$ steps. Counting a prefix with
a monotone membership test of cost $t$ takes $O((t+1)L)$ steps.
The same bounds apply to fresh words.
\end{lemma}
\begin{proof}
A child has weight at most three quarters of the parent weight.
Consequently $1+\lfloor\lgx s^3\rfloor$ decreases at each descent
from weight $s>1$, since $(3/4)^3<1/2$.

For a join with an empty tree, return the other tree. Link directly
if the ratio permits. Otherwise recursively join the inner child of
the heavy input with the small input, then rebalance with the outer
child. If the two original heavy-side children weigh $p,q$, with
$q$ inner, and the small input weighs $s$, we have $3s<p+q$,
$q\le3p$ and $p\le3q$. Thus
\[
            3(q+s)\le13p,\qquad 3p\le13(q+s).
\]
If a rotation is needed, let $a=y+x$ be the heavier weight after
recursion, with $y$ outer and $x$ inner, and let $c$ be its sibling's
weight. We have $3c<a\le13c/3$. Reflect the following constructions
as needed to preserve the order.
\begin{itemize}
\item For $x<2y$, group $x$ with $c$, then link to $y$.
Here $x\ge a/4>3c/4$, $x<2a/3\le26c/9$, $y>a/3>c$
and $y\le3x$. Both forks have ratio at most three.
\item For $x\ge2y$, split $x$ at its root. Both pieces, $y$ and $c$
are in $[x/4,3x/4]$. Indeed $2y\le x\le3y$ and
$2c<x\le13c/4$. Pair consecutive pieces, then link the two results.
Each pair has ratio at most three, as do the sums.
\end{itemize}
Updating the summaries takes constant work per changed fork. The sum
of the two input depth bounds drops in the recursive call. A split
descends one path and makes at most one join per level. Selection
and a splice use a constant number of splits and joins.

For a prefix count, test the last key in the left child. If it passes,
include that child's size and descend right. Otherwise descend left.
At a leaf test its key. This proves the last estimate.
\end{proof}

Closed and strict ranks have constant-cost membership tests, using
the order in opposite directions. To find the first rank disagreement,
count the prefix of agreements and select the next key if present.
The proof of Proposition~\ref{prop:pass} uses monotonicity only on
the pairs of frontiers there specified.

\subsection{Two comparable changes}
Each slot stores a word $W_j$ with its length, alphabet dictionary,
profile axis, normalized tree and output dictionary. The words of
the $q$ slots concatenate to the live word. Put $T_0=\varnothing$
and require
\[
                  T_j=P(T_{j-1},W_j)\qquad(1\le j\le q).
\]
Each normalized tree must use its actual incoming $T_{j-1}$. Empty
slots pass the frontier unchanged. Cache $|T_q|$, which is exact by
Lemma~\ref{lem:cap}. Building a length-$d$ slot from any incoming
root costs $O((d+1)L^2)$ by the static construction and a forward
scan to obtain the output. Each letter in the scan needs two ranks
and a splice, replacing the successor or appending the new top.

\begin{lemma}\label{lem:edit}
One rank edit to a chain with $q\ge1$ slots of maximum length $m'$
preserves the number of slots and increases each length by at most
one. It restores the frontier invariant and returns the new optimum
in $O((q+m'+1)L^2)$ steps and fresh words.
\end{lemma}
\begin{proof}
Locate the slot by subtracting lengths. For insertion stop at the
first slot whose length is at least the remaining rank. For deletion
the inequality is strict. Thus a boundary insertion goes to the
left, and a deletion skips empty slots.

For a single insertion or deletion the two versions of the changed
slot have words $UV$ and $UxV$. Let $T$ be their common input,
$D=P(T,U)$ and $C_0$ the result of removing the least member of
$D$ at least $x$, if present. Just before the suffix $V$ the sets
are $D$ and $C_0\cup\{x\}$. Both contain $C_0$, with excess at most
one, even when an equal key was displaced. By Lemma~\ref{lem:extra}
both outputs contain
\[
                             M_0=P(C_0,V)
\]
with excess at most one.

Compute $M_0$ by local replay and rebuild the edited block. First
change the input of the remaining chain from the old output to
$M_0$, then change it from $M_0$ to the new output. In each pass
use Proposition~\ref{prop:pass} in sequence. At the next slot the
old and new inputs again satisfy the one-extra condition by
Lemma~\ref{lem:extra}. Induction restores the invariant for the
entire remaining chain. The intermediate frontier need not arise
from an actual rank edit.

A substitution performs a deletion followed by an insertion at
the same rank before any rebuilding step. They can affect different
slots, but only the insertion can increase a slot length. The
intermediate word is shorter. Reading the last output size takes at
most a scan of the headers, already within the bound.
\end{proof}

\section{Two generations}\label{sec:schedule}
A permanently fixed partition would permit repeated insertions in one
slot. Instead we maintain a second chain in a disjoint allocation
region. It represents a growing prefix of the \emph{current} word.
This allows us to retire a whole generation of persistent nodes in
constant time without finding the last user of each node.

At age $0\le i<b$, the live chain represents the entire word $w$,
and the second chain, called the shadow, represents a prefix $p$.
Both satisfy the frontier invariant from the empty input. We require
\begin{equation}\label{eq:age}
\begin{array}{lcc}
 &\text{slots}&\text{maximum length}\\
 \text{live}&b&3b+i\\
 \text{shadow}&i&2b+i
\end{array}
\qquad w=pv,\qquad |v|\le(b-i)b .
\end{equation}
The live header holds the answer, the parameter $b$, the age and
the slot root. At initialization build $b$ consecutive chunks of at
most $b$ letters, padding with empty slots. Since $n\le b^2$, this
gives~\eqref{eq:age} with $i=0$ and an empty shadow.

\begin{lemma}\label{lem:round}
One request preserves~\eqref{eq:age} at the next age modulo $b$,
uses $O(bL^2)$ steps and fresh words, and leaves the live answer exact.
\end{lemma}
\begin{proof}
First scan the shadow headers and apply the edit there exactly when
its rank is strictly less than $|p|$. An insertion at the endpoint
belongs to the uncopied suffix. If the rank is inside, the suffix
is unchanged. Otherwise the old prefix remains valid and the suffix
grows by at most one. This covers all three kinds of edit, and the
empty shadow never receives an edit. Let $k$ be the updated prefix
length.

Apply the edit to the live chain. Update its header and take up to
$2b$ letters starting at rank $k$ in the edited word. Transfer the
letters in order to a reversed list in the shadow region, one letter
per step. Reverse that list and append a newly built slot to the
shadow, even if the list is empty. Use the last shadow output as
input to this slot. The remaining length is at most
\[
              \max(0,(b-i)b+1-2b)\le(b-i-1)b .
\]
Each old slot has grown by at most one by Lemma~\ref{lem:edit}.
The new one has length at most $2b$. At the end of the $b$th round
the shadow therefore covers the whole word in $b$ slots of length
at most $3b$. Form its live header with a fresh answer and age zero.
Exchange the roles of the regions and reset the retired region.
Otherwise keep the updated live chain and the extended shadow.

Only key atoms and scalar fields pass between regions. No retained
tree points into the retired region. Extracting the letters skips
whole slots by length, traverses at most one initial partial slot
to reach $k$, then visits at most $2b$ letters plus the remaining
headers. The scans, transfer and header operations cost $O(b)$.
Lemma~\ref{lem:edit} and the one new slot give the claimed total,
also when $b=1$.
\end{proof}

\section{A fixed program and its resources}\label{sec:ram}
We describe the accounting in some detail because persistent trees
can retain old versions even when the logical data are small.

\subsection{Instructions and storage}
A reference is a tagged integer, key or local address. A pair occupies
two words, each a reference. Each bank consists of an indexed array of
pairs, a root and a count of used pairs. Allocation writes the next
pair and advances the count. Ordinary writes preserve the previous
allocated prefix. Resetting a bank drops its root and sets its count
to zero. The unused cells continue to occupy space.

The machine has a fixed controller, a read-only array of instructions,
a forward input tape and a stack. An instruction consists of a tag
and at most three numerical addresses. The program table contains
the images of a zero instruction, bootstrap and the three calls in
Lemma~\ref{lem:round}. It is independent of both the capacity and the
key type. A program counter selects a single instruction. The
processor evaluates a primitive, sequences two computations, constructs
a pair, branches, binds a recursive body or invokes it. Returning
handles one stack frame. A primitive copies a reference, takes a
projection, tests a tag, supplies zero or one, performs one of the
integer operations of Section~1 or compares two key atoms by $<$.
No primitive inspects a variable-length tree.

The transition count charges one for a primitive, two in addition
to the executed subcomputations for sequencing or branching, three
for pair formation besides its two operands, and one each for binding
and invoking a recursive body. These are instruction descents and
stack returns. An input step reads at most one key. A controller step
can do a bounded number of register operations and indexed accesses.
For instance, preparing the live call writes four pairs. The packet
carrying the new letters is a list, and every transfer of a letter
is charged separately. The live header makes a length query one
indexed pair read followed by a projection.

The implementation first proves runs on logical pairs. An address
represents a pair if it belongs to the allocated prefix and its
fields represent the two components. A new allocation preserves
all earlier representations in that bank. Induction on an instruction
execution therefore gives the same return value and time on references,
including the two evaluations sharing an input in pair formation.
Next, replacing an abstract heap by an array with a count preserves
reads and writes at these indices. Finally give each instruction
node the address of its first occurrence in the fixed image. Fetching
there gives its encoding, so an induction on transitions identifies
numerical execution with the tree program, including the stack of
saved addresses. Only the numerical program runs on the input.

\subsection{Time and allocation bounds}
Write $\ell(u)=1+\lfloor\lgx(u+1)\rfloor$, so $L=\ell(n)$.
The controller tests successive integers from one until $b^2\ge n$.
For $b>1$ we have $(b-1)^2<n$ and $b\le2(b-1)$, hence $b^2\le4N$,
also true for $b=1$. Set
\[
             M=16(b+1)^2,\qquad D=\ell(M),\qquad S=NL^2.
\]
Then $M\le256N$ and $D\le10L$. In particular the logarithmic tree
bounds used above apply throughout. The numerical proofs allow
$3(b^2+2)\le M$ and $4b+1\le M$ for intermediate weights and slot sizes.
They bound the jump sums and arithmetic results at each program call.

To see the orders of growth directly, after loading the raw keys the
bootstrap constructs $b$ slots at cost $O((b+1)L^2)$ each. A request
changes at most two slots per chain by local rebuilding, performs at
most four passes per chain of at most $b$ slots each, and builds one
additional shadow slot. The other traversals in Lemma~\ref{lem:round}
are linear in $b$. Thus initialization after provisioning takes
$O(b^2L^2)$ steps and one request takes $O(bL^2)$ steps. The constants
in the following accounting are the conservative ones used by the
formal program.

\begin{table}[ht]
\centering\small
\caption{Instruction budgets obtained by expanding the program calls.
A block of length $d$ uses $d+1$ times the second entry.}\label{tab:cost}
\begin{tabular}{@{}lr@{}}
\toprule
Routine & Upper budget\\
\midrule
Change one dictionary key & $178+11004D+27108D^2$\\
Build a block, per unit & $3307+29477D+136340D^2$\\
One unchanged slot on one pass & $1207+25339D+210004D^2$\\
\bottomrule
\end{tabular}
\end{table}

Let $P_0$ be the initialization budget starting at the search for $b$,
and $U$ the request budget. Table~\ref{tab:cost} uses the instruction
counts above. In the proof, the boot call is supplemented by
$b^2+b+2$ steps for selection, loading and control. The three edit
calls are supplemented by $2b+10$ for communication and control.
Expanding the budgets gives
\begin{align*}
 P_0={}&126+(3500+29477D+136340D^2)b\\
       &+(3394+29477D+136340D^2)b^2,\\
 U={}&32860+309309D+1335492D^2\\
     &+(68756+828400D+4240984D^2)b.
\end{align*}
Using $D,b\ge1$ gives $P_0\le338654D^2b^2$ and $U\le6815801D^2b$.
Consequently
\[
 G=P_0+bU\le7154455D^2b^2\le3\,000\,000\,000S,
 \qquad U\le700\,000\,000L^2 b .
\]

At age $i$, the live and shadow banks have used at most $G+iU$ and
$iU$ pairs, respectively. To prove this, each processor step allocates
at most one pair. For the controller also count the writes for call
arguments and the transfer. The boot bound covers the input list,
and the per-request bound covers at most $U$ additional pairs in
\emph{each} bank. On promotion the new live bank has used at most
$bU\le G$ pairs, and the other count resets. This proves the
induction, including old roots and all temporary allocations. In
particular the two counts between requests are bounded by $2G$ and
$G$.

\subsection{Peak space and cold start}
Allow 48 controller words, six processor words, five per stack frame
and two per used pair. Include the unconsumed input, which is exhausted
before the first processor call. The active count increases by at most
20 words on a transition. Indeed a processor step pushes at most one
frame or allocates a pair, and a dispatch can add at most four pairs
and launch the six-word processor. The other transitions satisfy the
same bound. At the start of loading or an edit this count is at most
$48+6G+n$. At any intervening time it is therefore at most
\[
                 48+6G+n+20G\le A=80\,000\,000\,000S .
\]
Provision each bank with $A$ \emph{pairs}. The slack makes the
preceding active-count bound more than sufficient for every write.
Formally the array simulation also allows a write that extends a
shorter array. Starting with full arrays, the active bound after
each batch of writes places the last write within the reserved range,
so that branch is never used. A reset leaves the array length
unchanged. All program reads of pointers address the active prefix.
In a retired part the old address fields still fit the array bound.

The numerical machine counts both array lengths in full together
with the stack, tape, registers and code. Even counting the active
pairs twice gives an upper bound of $5A+4R$ words, where $R$ is the
constant number of ROM instructions. The input tape and stack use
only sequential operations, implementable by moving cursors.

The cold start begins with power one. Double until the power exceeds
$n+1$, obtaining $L$ increments. Compute $A$ and write one zero pair
in each of the two ranges at each successive index. These writes
initialize the reserved arrays without copying their preceding
prefixes. Including the two changes of phase, the setup lasts
$(L+1)+(A+1)$ steps. The program then selects $b$, loads the keys
into a reversed list, restores their order and invokes the block
construction. This accounts for the entire initial reservation even
on an empty input.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
The initial packing and Lemma~\ref{lem:round} give the invariant and
Lemma~\ref{lem:cap} gives the reported length. Put
$C=500\,000\,000\,000+4R$. The initialization time and peak word
count are each at most $CS$, and every request including its reply
takes at most $CL^2b$ steps. Moreover
\[
                  CS\le C N^3 < 2^{\ell(C)+3L}.
\]
The processor uses integer magnitudes at most $M$. Setup uses powers
at most $2N$, the square test at most $b^2$, and intermediate products
at most $A$ when forming the reservation. These numbers, the counters
and all addresses fit the displayed width with a constant number
of additional sign and tag bits. All choices of future legal requests
preserve the invariant. The program has no random choices, so every
finite prefix of an adaptive history satisfies the same conclusions.
\end{proof}

\section{Formal verification and scope}\label{sec:check}
The main declaration is
\file{DynamicLIS.Square.RAM.exact_dynamic_lis} in
\file{DynamicLIS/RamMain.lean}. It selects one valid numerical
layout and one constant before quantifying over capacities. For each
capacity the same $b$ works for every linearly ordered key type with
decidable comparisons. The output specification requires an attained
length and an upper bound on every strictly increasing sublist.

\begin{table}[ht]
\centering\small
\caption{Selected files under \file{lean/DynamicLIS/}.}\label{tab:lean}
\begin{tabular}{@{}ll@{}}
\toprule
Files & Checked step\\
\midrule
\file{Spec}, \file{Optimal}, \file{Inclusion}, \file{Monge} & Objective and frontier identities\\
\file{Splice}, \file{FastTree}, \file{Repath} & Merge, normalization and repair\\
\file{MeasuredJoin}, \file{MeasuredSplit} & Coded dictionary operations\\
\file{SquareMake}, \file{SquareForwardCell} & Build and pass programs\\
\file{SquareRound}, \file{SquareReal} & Scheduling and retirement\\
\file{SquarePolynomial}, \file{SquareBudget} & Instruction budgets\\
\file{RamTrail}, \file{RamAccess}, \file{RamRetired} & Setup, access and stale words\\
\file{RamNumeric}, \file{RamLower}, \file{RamMain} & Program counters and online theorem\\
\bottomrule
\end{tabular}
\end{table}

The predicate \file{Costed} requires a first completion to exist.
Every such completion must be within budget, satisfy its postcondition
and have an audited machine state at every prefix through completion.
The state includes both banks, their unused parts and the stack.
A read is certified by the address of the header and its actual first
field. A policy of any finite depth can stop or submit a legal edit,
then choose its continuation from the time and returned storage.
It can also use the time and state of initialization. The client may
observe the state but cannot change it except by legal requests.
The client's own storage is outside the bound.

\head{Reproduction.}
In the directory \file{lean/}, run \file{bash verify.sh --fresh}
with the pinned Lean toolchain. The project uses Lean core and Std.
The check prints the main type and audits the axioms, then replays
the main proof with the kernel. The allowed axioms are propositional
extensionality, classical choice and soundness of quotients.
The bounds count transitions and words of the specified RAM. They
give no guarantee on wall time, compiler optimizations or garbage
collection in the native Lean runtime.

\head{Independent tests.}
The optional executable tests compare the RAM with the quadratic
dynamic program that scores a position by one plus the largest score
at a strictly smaller earlier key, using zero for an empty maximum.
They also reconstruct the two partitions from the raw stored words.
On 320 histories with 10,996 edits, all 11,316 answers agreed, including
3,827 promotions. A second run used fixed arrays sized from the peak
observed in each history. It and the tree-code run reproduced the
answers, used counts and step counts.

The constants are too large for practical allocation. Even at
capacity zero the formal program provisions 80 billion pairs per
bank. The tests start at the search for $b$ with smaller zeroed
arrays. The proof covers cold initialization separately and proves
that equal initial heap views on admissible array backings give
the same active execution views and timing. The measurements are
independent checks. No test output or native evaluation is used
as a proof premise.

\end{document}